\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\JT}{\mathrm{JT}}
\newcommand{\T}{\mathcal T}
\newcommand{\N}{\mathbb N}
\newcommand{\Fr}{Fr\'echet}
\newcommand{\Ga}{G\^ateaux}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\jn}[1]{\lVert #1\rVert_{\JT}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\begin{document}

\title[Fr\'echet differentiability on subspaces]
{Fr\'echet differentiability on subspaces\\
of the James tree space}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 2026}
\subjclass[2020]{46B20, 46B03, 46G05}
\keywords{Fr\'echet differentiability, Asplund space, James tree space,
equivalent norm}

\begin{abstract}
We show that the James tree space admits an equivalent norm whose
restriction to every closed subspace is Fr\'echet differentiable on a
dense $G_\delta$ subset of that subspace. This answers a question of Godefroy,
Montesinos and Zizler in the negative. The norm can be chosen
arbitrarily close to the usual James tree norm.
\end{abstract}

\maketitle

\section{Introduction}

Recall that a separable Banach space $X$ has separable dual if and only
if every equivalent norm on $X$ has a point of \Fr{} differentiability
\cite[Theorem~8.26]{Fabian}. What can be said if one fixes a single
norm and considers its restrictions to closed subspaces? In 1995,
Godefroy, Montesinos and Zizler asked the following question
\cite[Problem~6(iii), p.~501]{GMZ}. See also \cite[p.~254]{Fabian}
and \cite[p.~7]{Russo}.

\begin{question}\label{q}
Let $X$ be a separable Banach space. Suppose that for each nonzero
closed subspace $Y$ of $X$ the norm of $Y$ inherited from $X$ has a
point of \Fr{} differentiability. Must $X^*$ be separable?
\end{question}

In \cite{GMZ} the hypothesis is stated only for infinite-dimensional
closed subspaces, since the finite-dimensional case is automatic.
We will give a negative answer to Question~\ref{q} by renorming the
James tree space $\JT$, a separable Banach space with nonseparable
dual. All spaces in this note are real. We write $\jn{\cdot}$ for
the usual norm on $\JT$.

\begin{theorem}\label{main}
For every $0<\varepsilon<1$ there is a norm $\norm{\cdot}$ on $\JT$
such that
\[
 (1-\varepsilon)\jn{x}\leq \norm{x}\leq\jn{x}
 \qquad (x\in\JT)
\]
and, for every closed subspace $Y$ of $\JT$, the restriction of
$\norm{\cdot}$ to $Y$ is \Fr{} differentiable on a dense $G_\delta$
subset of $Y$.
\end{theorem}

For each of several successive intervals of levels we weight the
square of the James tree norm by an increasing function of the
first level. To see the effect of starting a new interval we need
unit vectors with small sums on all segments. We first find such
vectors in every infinite-dimensional subspace. The weights will
then yield the compactness property in Lemma~\ref{compact} which
allows us to pass from \Ga{} to \Fr{} differentiability.

\section{Small sums on segments}

Let $\N=\{1,2,\ldots\}$ and let $\T=\bigcup_{n=0}^\infty\{0,1\}^n$, ordered by extension, and
write $|s|$ for the level of $s\in\T$. We denote by $K=\{0,1\}^{\N}$
the set of branches with its product topology. For $\beta\in K$ let
$\beta|_n$ be its initial segment of length $n$, with $\beta|_0$
the root. By a segment we mean a set
\[
 S=\{\beta|_n:a\leq n\leq b\},\qquad 0\leq a\leq b<\infty.
\]
Put $S^*(x)=\sum_{s\in S}x_s$. The space $\JT$ is the completion
of $c_{00}(\T)$ with respect to the norm
\[
 \jn{x}=\sup\left(\sum_{i=1}^r\abs{S_i^*(x)}^2\right)^{1/2},
\]
where the supremum is taken over all finite families
$S_1,\ldots,S_r$ of pairwise disjoint segments.
We refer to \cite{James} and \cite[Section~5]{ALMP} for the James
tree space. We recall the elementary properties that we will use.

For an interval $I$ of nonnegative integers let $P_I$ denote the
projection onto the levels in $I$. We use the notation $P_{<a}$,
$P_{\leq a}$, $P_{>a}$ and $P_{\geq a}$, with $P_{<0}=0$.
Intersecting a segment with the levels in $I$ gives a segment or
the empty set. Consequently $P_I$ is contractive, and
$\jn{P_{>n}x}\to0$ for every $x\in\JT$ by density. If
$I_1<\cdots<I_r$ are successive intervals, that is,
$\max I_i<\min I_{i+1}$ for $i<r$, then
\begin{equation}\label{lower}
 \sum_{i=1}^r\jn{P_{I_i}x}^2\leq\jn{x}^2.
\end{equation}
Indeed, for each $i$ we may use segments contained in the levels
of $I_i$ and then take the union of the resulting families.

For $\beta\in K$ the functional
$\beta^*(x)=\sum_{n=0}^\infty x_{\beta|_n}$, initially defined on
$c_{00}(\T)$, has norm one and extends to $\JT$. The series represents
the extension since $P_{\leq n}x\to x$. If $\beta\ne\gamma$, take a
node $s$ on $\beta$ outside $\gamma$. Testing on the canonical unit
vector $e_s$ gives
$\norm{\beta^*-\gamma^*}_{\JT^*}\geq1$. Thus $\JT$ is separable and
$\JT^*$ is nonseparable.

Write
\[
 p(x)=\sup\{\abs{S^*(x)}: S\text{ is a segment}\}.
\]
We will need the following observation.

\begin{lemma}\label{small}
Let $Y$ be an infinite-dimensional subspace of $\JT$. For every
$\eta>0$ there is a $y\in Y$ such that $\jn{y}=1$ and $p(y)<\eta$.
\end{lemma}

\begin{proof}
Choose vectors $y_j\in Y$ and $u_j\in c_{00}(\T)$ of James tree
norm one such that
\[
 \sum_{j=1}^\infty\jn{y_j-u_j}<1,\qquad
 u_j=P_{[a_j,b_j]}u_j,\qquad b_j<a_{j+1}.
\]
To do so, at each step choose $y_j$ in the kernel of the projection
onto all levels up to the end of the preceding interval. This is
possible since the projection has finite rank. Truncating $y_j$
sufficiently far out and normalizing gives $u_j$.

Fix a positive integer $m$ and put $\delta=1/m$. For $j\geq1$ let
\[
 f_j(\beta)=\beta^*(u_j),\qquad
 A_j=\{\beta\in K:\abs{f_j(\beta)}\geq\delta/2\}.
\]
At most $4m^2$ nodes of level $a_j$ lie on branches belonging to
$A_j$. Indeed, choosing one such branch through each of these nodes
gives disjoint segments between levels $a_j$ and $b_j$, each with
absolute sum at least $\delta/2$, whereas $\jn{u_j}=1$.

After passing to a subsequence there is a finite set $F\subset K$
such that $A_j$ is eventually contained in every open neighbourhood
of $F$. To see this, pass to a subsequence on which the number of
the above nodes is constant, say $d$. Choose a branch through each
node and pass to a further subsequence on which the resulting
$d$-tuples converge in $K^d$. Take $F$ to be the set of their limit
coordinates. The assertion follows since $a_j\to\infty$ and all
branches through the same node agree up to that level. If $d=0$,
take $F=\varnothing$.

We may also suppose that $(f_j(\beta))_j$ converges for each
$\beta\in F$. Keep the corresponding $y_j$ and relabel. Put
\[
 v_j=u_{2j}-u_{2j-1},\qquad
 B_j=\{\beta\in K:\abs{\beta^*(v_j)}\geq\delta\}.
\]
Each $B_j$ is closed, as the functions involved depend on finitely
many coordinates. Moreover, $B_j$ misses $F$ eventually, and
$B_j$ is eventually contained in every open neighbourhood of $F$.
The latter follows from $B_j\subset A_{2j}\cup A_{2j-1}$.
We may therefore choose $j_1<\cdots<j_m$ such that the sets
$B_{j_i}$ are pairwise disjoint. Indeed, after choosing sets missing
$F$, their union has open complement containing $F$.

Let $v=\sum_{i=1}^m v_{j_i}$. It follows from \eqref{lower} applied
to the $2m$ original intervals that $\jn{v}\geq\sqrt{2m}$. We claim
that $p(v)\leq7$. Consider a segment on a branch $\beta$. Of the
successive intervals $[a_{2j_i-1},b_{2j_i}]$, at most two meet the
level interval of the segment without being contained in it.
Each of these contributes at most $2$ in absolute value. For each
interval contained in the level interval, the contribution is
$\beta^*(v_{j_i})$. At most one of these has absolute value at least
$\delta$, and its absolute value is at most $2$.
Hence $p(v)\leq 4+2+m\delta=7$.

Replacing every $u_j$ occurring in $v$ by $y_j$ gives a vector
$w\in Y$ with $\jn{w-v}<1$. Thus
\[
 \frac{p(w)}{\jn{w}}\leq\frac{8}{\sqrt{2m}-1}.
\]
Choosing $m$ large enough and normalizing $w$ proves the lemma.
\end{proof}

\section{An equivalent norm on the James tree space}

Fix $0<\varepsilon<1$ and let $c_a=1-\varepsilon 2^{-a}$ for
$a=0,1,\ldots$. Define
\begin{equation}\label{newnorm}
 \norm{x}^2=\sup_{I_1<\cdots<I_r}
       \sum_{i=1}^r c_{\min I_i}\jn{P_{I_i}x}^2,
\end{equation}
where the supremum is taken over all finite families of successive
nonempty finite intervals of nonnegative integers. Each expression
under the supremum is the square of a seminorm. Taking the single
interval $[0,n]$ and letting $n\to\infty$ gives the first inequality
in
\begin{equation}\label{equiv}
 (1-\varepsilon)\jn{x}^2\leq\norm{x}^2\leq\jn{x}^2.
\end{equation}
The second follows from \eqref{lower}. In particular,
$\norm{\cdot}$ is an equivalent norm.

When computing $\norm{P_{<a}x}$ we may restrict the intervals to
levels below $a$, by shortening the last interval if necessary.
Thus for $a\geq0$ the seminorm
\[
 D_a(x)=\left(\norm{P_{<a}x}^2+c_a\jn{P_{\geq a}x}^2\right)^{1/2}
\]
satisfies $D_a(x)\leq\norm{x}$. Indeed, append $[a,b]$ to a family
below $a$ and let $b\to\infty$. We allow the family below $a$ to be
empty. The quantity $D_a(x)$ is what we obtain by insisting that
the last interval start at $a$ and extend to infinity.

\begin{lemma}\label{dense}
Let $Y$ be an infinite-dimensional closed subspace of $\JT$. For
each $a\geq0$ the set
\[
 U_a=\{x\in Y:D_a(x)<\norm{x}\}
\]
is open and dense in $Y$.
\end{lemma}

\begin{proof}
Openness is clear. Fix $x\in Y$ and $t>0$. For every $L\geq a$,
Lemma~\ref{small} applied to $Y\cap\ker P_{\leq L}$ gives $z_L$
in this subspace satisfying
\[
 \jn{z_L}=1,\qquad p(z_L)<2^{-L}.
\]
Put $x_L=P_{\leq L}x$ and $u_L=x_L+t z_L$. By appending the interval
$[L+1,b]$ and letting $b\to\infty$, we have
\begin{equation}\label{split}
 \norm{u_L}^2\geq\norm{x_L}^2+c_{L+1}t^2.
\end{equation}
We next estimate what happens if the last interval starts at $a$.
Put $w_L=P_{[a,L]}x$. For any family of disjoint segments
$S_1,\ldots,S_r$, at most $2^L$ of them meet both the levels up to
$L$ and the levels above $L$, since each such segment contains a
distinct node of level $L$. Denoting the indices of these segments
by $J$, we obtain
\begin{align*}
 \sum_{i=1}^r\abs{S_i^*(w_L+t z_L)}^2
 &\leq \jn{w_L}^2+t^2+
   2t\sum_{i\in J}\abs{S_i^*(w_L)}\abs{S_i^*(z_L)}\\
 &\leq \jn{w_L}^2+t^2+
   2t\jn{w_L}\,2^{L/2}p(z_L).
\end{align*}
As $P_{\geq a}u_L=w_L+t z_L$, taking the supremum gives
\[
 D_a(u_L)^2\leq D_a(x_L)^2+c_a t^2+
                    2t\jn{x}\,2^{-L/2}.
\]
Combining this with \eqref{split} and $D_a(x_L)\leq\norm{x_L}$ yields
\[
 \norm{u_L}^2-D_a(u_L)^2
 \geq(c_{L+1}-c_a)t^2-2t\jn{x}\,2^{-L/2}.
\]
Although $u_L$ need not belong to $Y$, we have
$\jn{x+t z_L-u_L}=\jn{P_{>L}x}\to0$. Both seminorms are bounded
by $\jn{\cdot}$ and both sequences are bounded. It follows that
\[
 \liminf_{L\to\infty}
 \big(\norm{x+t z_L}^2-D_a(x+t z_L)^2\big)
 \geq (1-c_a)t^2>0.
\]
Thus $x+t z_L\in U_a$ for large $L$. Since $\norm{t z_L}\leq t$
and $t>0$ was arbitrary, the assertion follows.
\end{proof}

We now describe a norming set for \eqref{newnorm}. Let $\mathcal M$
consist of all functionals
\begin{equation}\label{functional}
 f=\sum_{i=1}^r \lambda_i\sqrt{c_{a_i}}\, f_i\circ P_{I_i},
 \qquad
 I_i=[a_i,b_i],\quad I_1<\cdots<I_r,
\end{equation}
where $\lambda_i\geq0$, $\sum_i\lambda_i^2\leq1$ and
$f_i$ belongs to the dual unit ball for $\jn{\cdot}$.
By the Cauchy--Schwarz inequality and the Hahn--Banach theorem,
\[
 \norm{x}=\sup_{f\in\mathcal M} f(x).
\]
In particular, $\mathcal M$ lies in the dual unit ball for the new
norm. We denote the corresponding dual norm by $\norm{\cdot}_*$.

\begin{lemma}\label{compact}
Suppose that $x\in\JT$ satisfies $D_a(x)<\norm{x}$ for every
$a\geq0$. If $(f_n)$ is a sequence in $\mathcal M$ with
$f_n(x)\to\norm{x}$, then $(f_n)$ is relatively norm compact in
$\JT^*$.
\end{lemma}

\begin{proof}
Fix a representation \eqref{functional} of each $f_n$, using a
second index $n$ on the data. Put
\[
 d_{i,n}=\sqrt{c_{a_{i,n}}}\,\jn{P_{I_{i,n}}x},\qquad
 d_n=(d_{i,n})_i,\qquad \lambda_n=(\lambda_{i,n})_i.
\]
We have
\[
 f_n(x)\leq\langle\lambda_n,d_n\rangle
 \leq\norm{d_n}_2\leq\norm{x}.
\]
Since $x\ne0$ and $\norm{\lambda_n}_2\leq1$, we obtain
\begin{equation}\label{coeff}
 \norm{d_n}_2\longrightarrow\norm{x},\qquad
 \left\|\lambda_n-\frac{d_n}{\norm{x}}\right\|_2^2
 \leq 2-\frac{2f_n(x)}{\norm{x}}\longrightarrow0.
\end{equation}

Fix an integer $k\geq0$. We first claim that the right endpoints of
all the intervals starting at or before $k$ are bounded, uniformly
in $n$. Otherwise, passing to a subsequence, we find in the $n$th
family an interval $[a,b_n]$ with $a\leq k$ fixed and $b_n\to\infty$.
The preceding intervals end before $a$ and those following it start
after $b_n$. Hence, by \eqref{newnorm} and \eqref{lower},
\[
 \norm{d_n}_2^2\leq
 \norm{P_{<a}x}^2+c_a\jn{P_{[a,b_n]}x}^2
                  +\jn{P_{>b_n}x}^2.
\]
The right hand side tends to $D_a(x)^2<\norm{x}^2$, contradicting
\eqref{coeff}.

Write $f_n=g_n+h_n$, where $g_n$ is the sum of the terms in
\eqref{functional} with $a_{i,n}\leq k$. By the claim, $(g_n)$ lies
in a fixed finite-dimensional space spanned by coordinate
functionals. Also $\norm{g_n}_*\leq1$. On the other hand,
Cauchy--Schwarz and \eqref{newnorm} give
\[
 \norm{h_n}_*\leq
 \left(\sum_{a_{i,n}>k}\lambda_{i,n}^2\right)^{1/2}.
\]
Using \eqref{coeff} and then \eqref{lower} we conclude that
\[
 \limsup_n\norm{h_n}_*
 \leq \frac{1}{\norm{x}}
 \limsup_n\left(\sum_{a_{i,n}>k}d_{i,n}^2\right)^{1/2}
 \leq\frac{\jn{P_{>k}x}}{\norm{x}}.
\]
The last expression tends to zero as $k\to\infty$. Thus for every
$\rho>0$ all but finitely many $f_n$ are within $\rho$ of a bounded
subset of a fixed finite-dimensional space. This proves total
boundedness and hence the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The estimates follow from \eqref{equiv}. Let $Y$ be a nonzero closed
subspace of $\JT$. By Mazur's theorem, the points of \Ga{}
differentiability of the restricted norm form a dense $G_\delta$
subset $G$ of $Y$. We recall briefly why this holds. Take a countable
dense set $H$ in $Y$. For each $h\in H$ and $m\in\N$, the set
\[
 \bigcup_{t>0}\left\{y\in Y:
 \norm{y+th}+\norm{y-th}-2\norm{y}<t/m\right\}
\]
is open and dense, by differentiability of a convex function of
one real variable on a dense set. By convexity the quotient of the
symmetric difference above by $t$ decreases as $t\downarrow0$.
Thus, at any point in the intersection over $h$ and $m$, the left
and right derivatives agree along every $h\in H$. They agree in
every direction since, for fixed $t\ne0$, the map
$h\mapsto (\norm{y+th}-\norm{y})/t$ is $1$-Lipschitz. A supporting
functional then gives the derivative. The converse is immediate,
so the assertion follows from the Baire category theorem.

If $Y$ is finite-dimensional, \Ga{} differentiability implies \Fr{}
differentiability by compactness of the unit sphere. Otherwise, by
Lemma~\ref{dense} and the Baire category theorem,
\[
 G\cap\bigcap_{a=0}^\infty U_a
\]
is a dense $G_\delta$ subset of $Y$. Fix $x$ in this intersection and
denote by $y^*$ the derivative of the restricted norm at $x$. It is
the unique norm-one functional on $Y$ taking the value $\norm{x}$
at $x$.

Let $h_n\in Y\setminus\{0\}$ tend to zero. Choose $f_n\in\mathcal M$
such that
\[
 \norm{x+h_n}\leq f_n(x+h_n)+\norm{h_n}^2.
\]
Since $f_n(x)\geq\norm{x}-2\norm{h_n}-\norm{h_n}^2$, we have
$f_n(x)\to\norm{x}$. By Lemma~\ref{compact}, every subsequence
of $(f_n)$ has a further subsequence converging in norm to a
functional whose restriction to $Y$ is $y^*$. Hence
$\norm{f_n|_Y-y^*}_{Y^*}\to0$, where $Y$ carries the new norm.
Consequently
\begin{align*}
 0&\leq \norm{x+h_n}-\norm{x}-y^*(h_n)\\
  &\leq \norm{f_n|_Y-y^*}_{Y^*}\norm{h_n}+\norm{h_n}^2
   =o(\norm{h_n}).
\end{align*}
This proves \Fr{} differentiability on $Y$ at $x$. The case
$Y=\{0\}$ is immediate.
\end{proof}

\begin{remark}
It is important here that we consider closed subspaces. In fact, the
restriction of the norm in \eqref{newnorm} to $c_{00}(\T)$ is nowhere
\Ga{} differentiable. To see this, fix $0\ne x\in c_{00}(\T)$ and
choose $s$ in its support of largest level $b$. In computing
$\norm{x}^2$ we may cut all intervals and segments at level $b$.
There are then only finitely many choices, so the supremum is attained.

In any such maximizing family the last interval must end at $b$, since
otherwise we could append $[b,b]$. Write $[a,b]$ for this last
interval. In a family of disjoint segments realizing
$\jn{P_{[a,b]}x}$ within these levels, some segment $S$ must contain
$s$, since otherwise we could add $\{s\}$. Also $S^*(x)\ne0$, since
otherwise replacing $S$ by $\{s\}$ would increase the sum of squares.

Let $u$ be a child of $s$. We may keep the original family or extend
the last interval to $b+1$ and replace $S$ by $S\cup\{u\}$. Thus for
every real $t$,
\[
 \norm{x+t e_u}^2\geq\norm{x}^2+
 c_a\max\{0,2t S^*(x)+t^2\}.
\]
The function $t\mapsto\norm{x+t e_u}^2$ has a minimum at zero.
Along $t$ of the same sign as $S^*(x)$ its difference quotient at
zero has absolute value at least $2c_a\abs{S^*(x)}$. Hence it is
not differentiable there. This proves the assertion, as the norm
is also nondifferentiable at the origin.
\end{remark}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author obtained the manuscript
only after an initial request to solve the problem and a series of
follow-up prompts. The author's role was limited to providing these
prompts. The author contributed no original mathematical work or text.

\end{document}